\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,helvet,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[margin=1.02in,top=0.99in,bottom=1.00in,headheight=15pt,headsep=20pt,footskip=31pt]{geometry}
\usepackage{xcolor,fancyhdr,titlesec,microtype}
\definecolor{ink}{HTML}{152D44}
\definecolor{sea}{HTML}{03655F}
\definecolor{rust}{HTML}{884227}
\usepackage[colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,pdfauthor={Joshua Wicoff},pdftitle={First-Fit coloring of intervals of at most two lengths}]{hyperref}
\titleformat{\section}{\Large\sffamily\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\large\sffamily\bfseries\color{sea}}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{10pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt}{4pt}
\newcommand{\lead}[1]{\textcolor{sea}{\textbf{#1.}}\enspace}
\newcommand{\done}{\hfill\(\square\)}
\newcommand{\eps}{\varepsilon}
\newcommand{\pos}[1]{(#1)_{+}}

\newcommand{\nxt}{\clearpage}
\newcommand{\thm}[2]{\textbf{\textcolor{ink}{Theorem #1}\enspace (#2).}\enspace}
\begin{document}
{\color{ink}\sffamily\bfseries\fontsize{24}{28}\selectfont
First-Fit coloring of intervals\\of at most two lengths\par}
\vspace{4pt}
{\large \href{https://orcid.org/0009-0004-8884-2305}{Joshua Wicoff}}\quad{\sffamily\color{sea}Independent Researcher\quad {\normalfont\small\href{https://joshuawicoff.com/contact/}{Contact}}}\par
\vspace{5pt}
\lead{Abstract}A long interval may have arbitrarily many disjoint short neighbors. To bound its First-Fit color we count which smaller colors can be represented simultaneously. For closed intervals of at most two lengths we obtain $33m\le116\omega-61$, uniformly in their ratio, where $m$ is the number of colors and $\omega$ the clique number. Six groups of long intervals with separate unit families give $\omega=5k$ and $m=13k-1$ for each fixed ratio greater than three. Separately, for arbitrary endpoint choices, including coincident open and closed copies, we obtain $250m<999\omega$ for every ratio.

\section{Model and results}
Consider a finite indexed family of bounded real intervals of positive length. Its graph has one vertex per occurrence, with an edge for nonempty intersection. Endpoints may be included independently at both ends of every interval. Length means right coordinate minus left coordinate, regardless of inclusion. The \emph{hull} includes both coordinates. Coincident copies are distinct vertices. Write $w=\omega(G)$ for the largest clique size.

In any permutation of the vertices, First-Fit assigns the least positive integer absent from earlier neighbors. Write $c(I)$ for the assigned color and $m$ for the number of colors in this order. The colors are consecutive, so $m$ is also the largest one. Its maximum over orders is the Grundy number. Only adjacency to earlier vertices is needed. All upper bounds apply to \emph{every} order of \emph{every nonempty} graph admitting one representation of the indicated kind. Across that representation there are at most two lengths. Scale the shorter to $1$, the other to $L>1$. With one length set $L=1$ and call every interval short. The representation and $L$ may vary with the graph.

\thm{1}{Six sites}For every real $L>3$ and integer $k\ge1$ there is a closed family of lengths $1,L$ and an order with $w=5k$ and $m=13k-1$. Changing endpoint flags independently preserves this example.

\thm{2}{Closed and restricted mixed representations}If there is no pair $[a,b]$, $(a,b)$ with the same coordinates, then $33m\le116w-61$. This includes all closed families.

\thm{3}{Arbitrary endpoints}Without any restriction on the endpoint flags, $250m<999w$.

\lead{Reading guide}Section 2 proves Theorem 1. Section 3 gives common facts. Section 4 proves Theorem 2 independently of the mixed estimates. Section 5 covers $L\le3$ for Theorem 3. For $L>3$, Section 6 bounds the colors at a short interval, Section 7 selects a second long interval, and Section 8 completes the count. Section 9 gives the asymptotic interpretation. The appendix records checks of the order, contacts and arithmetic.
\nxt
\section{Six groups and an arrival order}
\lead{A unit family}The ordered graph is the equal-length example of Chrobak and \'Slusarek [1, Theorem 4, Figure 3]. We give coordinates for an arbitrarily small excess over span three, as in the short-span setting of Curbelo [2, Theorem 2.5]. Fix an integer $u\ge2$ and a spacing $\eta>0$ with $u\eta<1/4$. Present three batches of closed unit intervals in the displayed order, with increasing indices in each batch. The table gives starts and the colors to be proved.
\begin{center}
\begin{tabular}{@{}llll@{}}\toprule
Batch & Indices & Left coordinate & Color\\\midrule
$L_j$ & $0\le j\le u-1$ & $j\eta$ & $j+1$\\
$R_j$ & $0\le j\le u-2$ & $2+(j+1/4)\eta$ & $j+1$\\
$M_i$ & $0\le i\le u-2$ & $1+(i+1/2)\eta$ & $u+i+1$\\\bottomrule
\end{tabular}
\end{center}
Each batch is a clique by its start spread. The first two batches are mutually disjoint, giving their stated colors. The signed overlaps of $M_i$ with $L_j,R_j$ are $(j-i-1/2)\eta$ and $(i-j+1/4)\eta$, respectively. Thus $M_i$ meets the left indices $j\ge i+1$ and right indices $j\le i$. They supply $i+2,\ldots,u$ and $1,\ldots,i+1$. Earlier middles add $u+1,\ldots,u+i$. This proves the table by induction, including availability of the assigned color.

A clique meeting the left and middle batches, with largest middle index $i$, has at most $(i+1)+(u-i-1)=u$ vertices. For right and middle use the least middle index $i$ to get $(u-1-i)+(i+1)=u$. No clique meets both outer batches. The left batch attains $u$. The span is $3+(u-7/4)\eta$ and the palette is $1,\ldots,2u-1$.

\lead{Placement}Let $d=3(L+1)/4$. At sites $j=1,\ldots,6$ take $b_j$ copies of $[jd,jd+L]$ as group $G_j$, and a unit family of parameter $u_j$, where
\[
 (b_j)=k(2,3,2,2,3,2),\qquad (u_j)=k(2,2,3,3,2,2).
\]
Consecutive sites overlap by $L-d=(L-3)/4>0$. Nonconsecutive ones have gap at least $2d-L=(L+3)/2>3$. Center the span of family $j$ in
\[
 ((j-1)d+L,\ (j+1)d).
\]
This segment lies inside its own site and misses every other, also for $j=1,6$. Consecutive segments have gap $L-d$. Choose $0<3k\eta<\min\{1/4,(L-3)/2\}$. Every span fits strictly, so each short meets exactly the long copies of its site among the longs.

\lead{Width}A clique with a short has size at most $b_j+u_j$ at its site. These six sums in units of $k$ are $4,5,5,5,5,4$. A long-only clique uses at most two consecutive sites, with adjacent sums $5,5,4,5,5$ in the same units. The first two groups attain $5k$.
\nxt
\subsection*{Completing the order}
Present the unit families at sites $1$ through $6$ first. Then present the whole long groups in order $G_1,G_6,G_2,G_5,G_4,G_3$. In the table $[s,t]_{\mathbb Z}$ means all integer colors from $s$ to $t$. The third column is the entire forbidden set for the first copy.
\begin{center}
\begin{tabular}{@{}llll@{}}\toprule
Group & Earlier adjacent groups & Forbidden colors & Colors assigned\\\midrule
$G_1,G_6$ & none & $[1,4k-1]_{\mathbb Z}$ & $[4k,6k-1]_{\mathbb Z}$\\
$G_2,G_5$ & $G_1,G_6$, respectively & $[1,6k-1]_{\mathbb Z}$ & $[6k,9k-1]_{\mathbb Z}$\\
$G_4$ & $G_5$ & $[1,9k-1]_{\mathbb Z}$ & $[9k,11k-1]_{\mathbb Z}$\\
$G_3$ & $G_2,G_4$ & $[1,11k-1]_{\mathbb Z}$ & $[11k,13k-1]_{\mathbb Z}$\\\bottomrule
\end{tabular}
\end{center}
Indeed the local short palette ends at $6k-1$ at sites $3,4$ and at $4k-1$ elsewhere. Union with precisely the earlier groups in column two gives column three, row by row. Copy $r$, starting at $1$, sees in addition the first $r-1$ colors of its own block because the copies form a clique. The last copy of $G_3$ receives $13k-1$. Every edge has positive overlap and every nonedge a positive gap, so no endpoint choices change the calculation. This proves Theorem 1.\done

\section{Witnesses and endpoints}
\lead{Witnesses}A proper coloring by positive integers is a Grundy coloring if every vertex sees a neighbor of each smaller positive color. First-Fit has this property at arrival. For upper bounds any adjacent representative of a needed color may be used, even a later one. Conversely, presenting a Grundy coloring in increasing color order realizes it by First-Fit. Lower colors are present and properness leaves the intended color free.

\lead{Tips}Choose $\delta>0$ less than a quarter of the minimum positive spacing of distinct original endpoint coordinates. Move every omitted end inward by $\delta$ and include all resulting ends, called tips. Positive overlaps remain positive and gaps persist. A contact remains exactly when both facing ends were included. Thus the graph is unchanged. Distinct tips have separation at least $\delta$. Use tips for cuts and incidence, and \emph{original} lengths for all length arguments. A clique has a common point in this drawing, its largest left tip, by pairwise intersection. In the original drawing the same common-point property holds. If the maximum left and minimum right coordinates coincide, pairwise intersection forces every member to include that point. In particular $\chi(G)=w$, since processing by increasing left tip uses at most $w$ colors (all earlier neighbors cover the current left tip), and a clique requires $w$.

A neighbor missing both tips lies strictly inside. Its nominal length cannot be larger, since unequal original coordinates preserve their order. Equal length then forces equal hulls, with closed outer and fully open inner interval. Such an open copy covers every interval strictly inside the closed tips, by the separation of distinct tips.
\nxt
\lead{Deleting colors}Remove whole color classes from a Grundy coloring and compress the surviving labels in increasing order. Each required surviving lower label still has its witness. To restrict to intervals strictly between two tips, first delete all colors appearing through either boundary and then keep \emph{all} surviving interior occurrences. A neighbor of an interior interval leaving that region would meet a boundary. Hence the same witness argument applies. Further whole-color deletions can isolate the short intervals. These rules refer to adjacency, so the retained shorts may be studied with their original endpoints.

\section{Closed intervals and restricted endpoint choices}
Assume the hypothesis of Theorem 2. Write $n=w-1$ and $K=2w-1$. Every neighbor of a short interval $S$ meets at least one of its tips. The two tips have $2n$ neighbor positions, counting a spanning neighbor twice. At least $c(S)-1$ are needed for distinct lower colors. Consequently
\[
 c(S)\le K,\qquad
 \text{higher-color incidences at the tips of }S\ \le K-c(S). \tag{1}
\]
Every long neighbor of a long interval also meets a tip. For one length, $33K<116w-60$ suffices. For $w=1$ we have $m=1$. If $w\ge2$ and $m\le2w$, then $33m<116w-60$. Assume henceforth $m>2w$.

\subsection*{A cut through a high short interval}
Choose $X=[0,R]$ of color $m$ in the tip drawing, necessarily long. Select a neighbor in each color from $K+1$ to $m-1$, all long. Assign \emph{every} long neighbor of $X$ once to $A$ through $0$ or $B$ through $R$, breaking double membership arbitrarily. Let $a,b$ be the selected counts on these sides. Set
\[
 D_A=n-a,\qquad D_B=n-b,\qquad s=D_A+D_B=4w-2-m,
\]
since $a+b=m-2w$. Both deficits are nonnegative.

There is a short strictly inside $X$, since at most $2n$ neighbors meet its tips. Take such a short $P$ of greatest color $t$. The $m-1-t$ required colors above $t$ at $X$ must use its tips. If $H_0$ counts all long neighbors of $X$ with color at most $t$, then
\[
 H_0\le 2n-(m-1-t)=s-(K-t).
\]
Every long meeting $P$ meets $X$. Of $t-1$ representatives at $P$ for smaller colors, at least $t-1-H_0$ are short. Reserve an incidence for each of those shorts and two for $X$. The long neighbors of $X$ therefore use at most
\[
 2n-2-(t-1-H_0)=K-t-2+H_0\le s-2
\]
incidences at $P$. Take $p$ to be its less occupied tip in this count, either in a tie. Write $e_A^+,e_A^-$ for the selected and unselected counts in $A$ covering $p$, and $e_A$ for their sum, likewise on $B$. Then $e=e_A+e_B\le n$ and $2e\le s-2$. Opposite-side intervals avoiding $p$ are disjoint, one ending before $p$ and the other starting after it.
\nxt
\subsection*{The cost of a missing representative}
Sort the selected $A$ intervals by increasing left tip, then increasing right tip. Sort $B$ by decreasing right tip, then decreasing left tip. Identical ties are arbitrary. Fix $V=A_i=[\ell,d]$ avoiding $p$, so $\ell\le0\le d<p$. The first $i$ selected $A$ intervals cover $\ell$. The suffix starting at $i$ covers $[0,d]$. Indeed, a later left tip together with an earlier right tip would give strict containment, and the tie rule covers equal left tips.

Take any $z$ selected $B$ colors below $c(V)$ whose representatives miss $V$. We claim
\[
 z\le D_A+e_B^-+\max\{0,w-3i\}. \tag{2}
\]
Let $S$ be a short neighbor of $V$ missing $\ell$ of greatest color $u$, or put $u=0$ if absent. At $V$ take one witness of each color $u+1,\ldots,K$ and of the $z$ specified colors. These $K-u+z$ vertices are distinct, different from $X$ and unselected. In particular the unique selected representative of each specified color misses $V$. Every short on the list uses $\ell$.

At most $w-i$ witnesses use $\ell$. The rest are long through $d$, hence meet $X$. Those also through $0$ have at most $D_A$ places after $X$ and the $a$ selected intervals there. Those missing $0$ reach $R$ via $p$, costing at most $e_B^-$. If $u=0$ this proves (2) since $w-i\le K$.

Otherwise discard the $f$ listed witnesses meeting $S$. If selected $A$ intervals use at least $g$ incidences at $S$, then $f+g\le K-u$ by (1). These are disjoint sets of higher-colored neighbors. At least $z+g$ listed witnesses remain disjoint from $S$.

\lead{If $S$ misses $X$}It lies strictly between $\ell$ and $0$ since it meets $V$ and misses $\ell$. The first $i$ intervals span $S$. Taking $g=2i$ gives $z+2i\le w-i+D_A+e_B^-$.

\lead{If $S$ meets $X$}Choose a common point $y$ of $S,V,X$. The suffix covers $y$, so take $g=a-i+1$. Survivors left of $y$ miss $d$ and use $\ell$. Those right of $y$ miss $\ell$ and $0$, so are long through $d$. Thus $z+a-i+1\le w-i+e_B^-$, giving $z\le D_A+e_B^-$. This proves (2), with the reflected statement on $B$.

\subsection*{The strict rank count}
For $U=A,B$ keep the selected intervals avoiding $p$ of rank at least $\alpha_U=w/3-e_U/4>0$. Fewer than $\alpha_U$ positive ranks are below this cutoff. With $C_0=2w/3-1$, the retained sets satisfy
\[
 |U'|>C_0-D_U-e_U^++e_U/4.
\]
If $U'$ is empty this gives $C_0<D_U+e_U^+-e_U/4\le s+3e/4$. Otherwise reflect so the largest retained color is on $A_i$. Apply (2) with $z=|B'|$ and $w-3i\le3e_A/4$. Combining with the strict lower bound gives $C_0<D_B+e_B^+-e_B/4+D_A+e_B^-+3e_A/4=s+3e/4$. Hence
\[
 16w-24<24s+18e\le33s-18,\qquad 33m<116w-60.
\]
Integrality gives $33m\le116w-61$, as claimed.\done
\nxt
\section{Arbitrary endpoints through ratio three}
Choose $X$ of color $m$. Its whole neighborhood $N$ has exactly the colors $1,\ldots,m-1$ and clique number at most $n=w-1$. If $n=0$, then $m=1$. Otherwise partition $N$ into $n$ independent rows, allowing empty ones, by the increasing-left-tip argument of Section 3.

In a row of $r\ge2$ intervals, take a point of $X$ on each extreme member in the original representation. The intervening intervals lie between those points, are contained in $X$, and have disjoint interiors. Their nominal lengths imply $r-2\le |X|\le L$, where $|X|$ is length. Thus for $L<2$ we already have $m\le1+3n$.

Take one representative per color in $N$. At most $2n$ are not contained in $X$. Contained representatives whose colors occur just once in $N$ form a clique. Otherwise the higher of a disjoint pair needs another neighbor of the lower color, necessarily in $N$ by containment and the color of $X$. Thus at most $n$ contained representatives have unique colors. Every other contained representative costs a distinct extra vertex. Therefore
\[
 2(m-1)\le |N|+3n.
\]
For $L<3$, rows have size at most four and $m\le1+7n/2$.

\subsection*{The fifth position}
For $L=3$ let $r_5$ be the number of rows of size five. No row is larger, so
\[
 m-1\le 7n/2+r_5/2. \tag{3}
\]
If $r_5>0$, equality in the length count on each such row forces $X=[0,3]$ after translation. The extreme meetings are the points $0,3$ alone. The middle hulls must be $[0,1],[1,2],[2,3]$ with the first omitting $0$ and the last omitting $3$. The two internal contacts depend on the flags.

Call the three middle groups across these rows $B,C,D$. Delete all colors appearing elsewhere in $N$, at cost at most $2r_5+4(n-r_5)$. The retained middle vertices have all surviving smaller witnesses within the groups since they are contained in $X$ and $X$ has higher color. Compress and let $M$ be the palette size. Each group is a clique of size at most $r_5$. The two sides at each join are the vertices of its two groups containing the join. Their counts sum to at most $n$ per join. Write $s$ for the largest of the four counts.

Deleting all colors used on a smaller side at each join leaves separated cliques, with at most $r_5$ colors by the witness property. The pair containing $s$ costs at most $n-s$, the other at most $n/2$. Thus $M\le r_5+3n/2-s$.

Let $F$ be the vertices in $C$ containing both joins. If every label above $r_5$ occurs only in $F$, then $M\le r_5+s$. Otherwise take a highest label $H>r_5$ off $F$. Its vertex needs an external neighbor and so meets all of $F$, by contact or within $C$. It sees all larger and smaller labels, yet has degree at most $r_5-1+s$ since it can use only one other group. Again $M\le r_5+s$.

Average to get $M\le r_5+3n/4$. Restoring colors gives $m-1\le19n/4-r_5$. Weight this by $1/3$ and (3) by $2/3$ to get $m\le1+47n/12$. For $r_5=0$ use (3) alone. All cases give $250m<999w$.\done
\nxt
\section{A short interval with marked long neighbors}
This section uses ordinary counts. It applies to a Grundy coloring of unit intervals, or of intervals with lengths $1,L$ where $L>3$. Endpoint choices are unrestricted. The point of marking is to charge higher colors that already occupy space at a short interval.

\lead{Lemma 4}Let $S$ be short of color $u$. List one neighbor of each lower color, including every lower-colored short with the hull of $S$. This is possible since these copies and $S$ form a clique. Append $f$ long neighbors of distinct colors above $u$ as marks. Let $\ell,r$ count long intervals in the list meeting $S$ only at its left and right ends, respectively. Put $p=u+f-(2w-1)$. Then
\[
 p\le\max\left\{\min(\ell,r),\frac{w+2+\max(\ell,r)}3\right\},
 \qquad p-\ell\le\frac{w+2+r}{3}. \tag{4}
\]
If $S$ is not closed, $p\le0$. In particular a nonempty unit family with a Grundy coloring uses at most $(7w-1)/3$ colors.

\lead{Proof}For nonclosed $S$, each listed neighbor uses at least one tip, proving the assertion. Otherwise translate to $S=[0,1]$. Use the following partition of the list, with point memberships in the original representation. One-sided counts use a point sufficiently close on the indicated side, possible by finiteness.
\begin{center}
\begin{tabular}{@{}lll@{}}\toprule
Count & Intersection with $S$ & Special counts\\\midrule
$a=a_0+a_1+\ell$ & only $0$ & $a_0$ for $(-1,0]$, $a_1$ for $[-1,0]$\\
$b=b_0+b_1+r$ & only $1$ & $b_0$ for $[1,2)$, $b_1$ for $[1,2]$\\
$x$ & interior and $0$, missing $1$ & $X$ long\\
$y$ & interior and $1$, missing $0$ & $Y$ long\\
$c$ & both endpoints & \\
$o$ & neither endpoint & open copies $(0,1)$\\\bottomrule
\end{tabular}
\end{center}
Put $n=w-1$, $d_A=n-a-x-c$, $d_B=n-b-y-c$. These deficits bound the numbers of unlisted neighbors through $0,1$. The list has $2n+p$ vertices. Counting immediately inside each end gives $x+c+o\le n$ and $y+c+o\le n$, hence
\[
 o=p+c+d_A+d_B,\qquad a\ge p+c+d_B,\qquad b\ge p+c+d_A. \tag{5}
\]
We compare only listed short vertices by color. Each needed smaller color represented disjointly from such a vertex requires an unlisted replacement, one distinct vertex per color. Marks occupy positions but are never needed as smaller labels in these comparisons.

\lead{Open copies}At a listed $(0,1)$, a lower short right-contact color requires a replacement meeting the interior of $S$ and missing $1$ by properness. If it missed $0$ too, it would be a lower open copy already listed. Thus at most $d_A$ short right-contact colors are below that copy. By reflection at most $d_B$ short left-contact colors are below it.
\nxt
\subsection*{Contacts and ranks}
For a listed short left contact, count lower colors represented disjointly from it. Replacements meeting $S$ contain $0$ by the common-point property and cost at most $d_A$. For the remaining replacements, disjoint from $S$, the total bounds including that allowance are
\[
\begin{array}{ll}
 (-1,0] & w-a-X+d_A,\\
 {[-1,0]} & w-a_1-\ell-X+g_A+d_A,
\end{array} \tag{6}
\]
where $g_A$ counts \emph{all} copies of $(-1,0)$. Indeed an outside neighbor of $(-1,0]$ ends at or before $0$ and has length at least one. It contains a point just right of $-1$, already occupied by the $a$ contacts and $X$ long crossings. For $[-1,0]$ it contains $-1$ or is a copy counted by $g_A$. The long crossings cover $-1$ because they end at or before $1$ and have length greater than three. Long left contacts also cover $-1$.

Let $x_0$ count listed $[0,1)$ copies. Just left of $0$ one sees $a,g_A,x-x_0$ vertices in the respective groups. Just left of $1$ one sees $S$ and the groups $o,c,y,x_0$. Thus
\[
 g_A\le1+c+d_A+x_0,\qquad x_0\le n-o-c-y=b-p-c-d_A.
\]
In particular $g_A\le1+b-p$ and, by reflection, $g_B\le1+a-p$.

Order the $y-Y$ listed shorts by decreasing right tip, resolving ties arbitrarily. The tip at rank $i$ is in $[1,2)$ in the tip drawing. All $b$ contacts, the $Y$ long crossings and the first $i$ ranked shorts contain it. Indeed the ranked shorts meet $1$ and enter the interior, while the long crossings extend beyond $2$. A right contact ending at an omitted $2$ still reaches the ranked tip by strict original order.

Suppose the ranked short has a higher color than every short left contact. Each such contact color requires a different replacement. One \emph{disjoint from $S$} must be on the right, with original end at least $2$. Since it meets the ranked interval it covers its right tip. At tip $1$ this outside case is impossible. A replacement meeting $S$ misses $0$ by properness, so must use $1$, as every lower open copy was listed. Thus
\[
 a-\ell\le w-b-Y-i+d_B,\qquad K=w-b-Y-a+\ell+d_B. \tag{7}
\]
There are at most $\max(0,K)$ possible such ranks, without any assumption that colors vary monotonically.

\subsection*{The first maximum}
Suppose $p>\min(\ell,r)$ and $3p>w+2+\max(\ell,r)$. Then $p\ge1$ and $o>0$. Maximize the color among short contacts and the $o$ copies. An open winner would give $a-\ell\le d_B$ and $b-r\le d_A$, contradicting (5). Reflect so a left contact wins. An $a_0$ winner would need $b-r+o\le w-a-X+d_A$ by (6), impossible since $a+b+o-d_A\ge3p$.
\nxt
The winner is therefore in $a_1$. Let $y_-$ count the $y-Y$ shorts with smaller colors. The $b-r$, $o$ and $y_-$ colors all need replacements. The second line of (6) gives
\[
\begin{aligned}
 b-r+o+y_-&\le w-a_1-\ell-X+1+b-p+d_A,\\
 a_1&\le w+1-2p-c-d_B+r-\ell-X-y_- . \end{aligned}\tag{8}
\]
If $K\ge0$, (7) implies $y_-\ge y-Y-K=a-\ell-1-c-2d_B$. Inserting this in (8) and using (5) gives $a_1\le w+2-3p-c+r-X<0$. Thus $K<0$ and $y_-=y-Y$. Substituting $y=w-1-b-c-d_B$ in (8) yields
\[
 b\ge2p-2+a_1+\ell+X-r-Y,\qquad
 a_0+b+Y\ge3p-2+c+d_B+X-r>w+d_B. \tag{9}
\]

\subsection*{The second and third maxima}
Now maximize over $a_0,b_0,b_1,o$, using a count letter also for its group. An open winner forces $a_0\le d_B$, hence $a_1\ge p+c-\ell$ by (5). Equation (8) would imply $3p+2c+d_B+X+y_-\le w+1+r$, impossible. An $a_0$ winner fails by the same half-open bound as before. A $b_0$ winner needs $a_0\le w-b-Y+d_B$, contrary to (9).

A $b_1$ winner needs at least the $a_0$ and $o$ colors. The reflection of (6) gives
\[
\begin{aligned}
 a_0+o&\le w-b_1-r-Y+1+a-p+d_B,\\
 b_1&\le w+1-2p-c-d_A+\ell-r-Y+a_1.
\end{aligned}
\]
Consequently (9) implies
\[
 b_0=b-r-b_1\ge4p-w-3+c+d_A+X-r>d_A, \tag{10}
\]
using $3p>w+2+r$ and $p\ge1$.

Finally maximize over $a_0,b_0,o$. An open winner contradicts (10), a $b_0$ winner contradicts (9), and an $a_0$ winner needs $b_0+o\le w-a-X+d_A$. With (5) and (10) this gives
\[
 6p+3c+d_A+2d_B+2X\le 2w+3+r,
\]
contradicting $3p>w+2+r$. Each comparison has a winner since $o>0$, and the list has distinct labels. This proves the first part of (4). Subtract $\ell$ and use $\max(\ell,r)-3\ell\le r$ to obtain the second part.

For a unit family choose a maximum-color vertex and set $f=\ell=r=0$. The palette size is at most $2w-1+(w+2)/3=(7w-1)/3$. We use the weaker $7w/3$, valid also for an empty retained family.\done
\nxt
\section{Selecting a second long interval}
Assume $L>3$ and, for a contradiction, $m/w\ge4-\eps$ with $\eps=0.004=1/250$. All terminating decimals below are exact. We reset the local symbols of Section 6. A short has at most $2(w-1)$ neighbors through its tips and at most $w-1$ inner open copies. Its color is at most $3w-2$. Choose a long $X=[0,R]$ of color $m$ in the tip drawing. We will exclude certain ranks and groups of coincident copies before selecting a high long neighbor.

\subsection*{The point and the ranks}
There are $T$ long neighbors strictly inside $X$, all open copies of a closed $X$. Put $t=T/w$. Delete colors on neighbors through either tip of $X$ and on these $T$ vertices. At least $m-2w+1-T\ge0.996w+2$ labels below $m$ survive, since $T\le w-1$. All have interior short witnesses. By Section 3, all surviving interior shorts after compression satisfy the unit bound in Lemma 4. Hence there is a clique of size at least $3(m-2w+1-T)/7$. Take a common point $p$ in the tip drawing. Then $0<p<R$, and all $T$ cover $p$.

Assign all other long neighbors of $X$ once to $A$ through $0$ or $B$ through $R$, choosing either when both apply. From now on a \emph{mass} is a number of vertices divided by $w$. Colors and $T$ remain integers. Let $x,y$ be the masses from $A,B$ through $p$. Counting these sets, $X$, the $T$ and the short clique at $p$ gives
\[
 1+T+w(x+y)+3(m-2w+1-T)/7\le w,
 \quad 7(x+y)+4t\le13-3m/w-10/w\le1.012. \tag{11}
\]
For a candidate $V=[a,b]$ in $A$ avoiding $p$, we have $a\le0\le b<p$. Define $i$ as the mass in all of $A$ starting at or before $a$ and $j$ as the mass ending at or after $b$. Count all ties, the candidate itself and eligible members through $p$. These groups cover $[a,0]$ and $[0,b]$ respectively. On $B$ use reflection, interchanging $x,y$.

\subsection*{Exclusions before choosing a color}
For side $A$ define the following thresholds. Here $d,q$ allow for the exclusions on $A,B$ away from $p$, and $H$ includes the entire mass $y$.
\[
\begin{aligned}
 d&=.345+.25y-.30x,&q&=.345+.25x-.30y,\\
 H&=q+y,&\tau&=.1015+.30(H+t),\\
 \Delta&=(1-2q)/3-\eps,&
 \kappa&=(1+3H+3\eps-4\Delta)/7.
\end{aligned} \tag{12}
\]
Exclude candidates with $i<\tau$. For an originally closed candidate with $b>0$, let $C,F$ be the full masses of closed and fully open copies with its hull, counting $V$ in $C$. Exclude the whole closed group if
\[
 F-C\ge\Delta\quad\text{and}\quad\min(i,j+t)+C\le\kappa . \tag{13}
\]
Here $a<0$, since a closed long starting at $0$ reaches $R$. Thus $a+\delta\le0\le b-\delta$. All $F$ copies are in $A$ and avoid $p$, starting later and ending earlier than $V$.
\nxt
\subsection*{Cost of the exclusions}
Write $z_+=\max(z,0)$. The rank cutoff alone costs at most $\tau$ by the last excluded start, if there is one. Among groups satisfying (13) via $i+C\le\kappa$, at most one can lie outside this prefix. Indeed the open copies of an earlier such group start after its start and strictly before the next distinct closed start. A second rank would be at least $\tau+\Delta>\kappa$, by the checks below. For one additional group the combined cost is at most both $i$ and $\tau+C$, hence at most $(\tau+\kappa)/2$ by averaging.

For groups satisfying (13) via $j+t+C\le\kappa$, take the earliest start if any. Its $j$ includes the $x$ mass, its own $C$, and all closed and open copies of later qualifying groups. The later open copies still end after $b$ because distinct original ends differ by more than $4\delta$. These sets are disjoint. Every later $F'$ is at least $C'$. The extra $C$ in the test therefore gives $j+t+C$ at least $x+t$ plus twice the total qualifying closed mass. Counting overlaps only enlarges the cost bound, which is
\[
 U=\tau+\tfrac12\pos{\kappa-\tau}+\tfrac12\pos{\kappa-x-t}<d. \tag{14}
\]

\lead{Certificate}Enlarge (11) to the simplex $x,y,t\ge0$, $7(x+y)+4t\le1.015$. Its vertices are the origin and the three axis points below. The function $U-d$ is convex as a sum of affine and positive-part terms. Each point is a convex combination of the vertices, so strict negativity there suffices. Use $21\kappa=-.916+17q+9y$.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}\toprule
Nonzero entry & $d$ & $q$ & $\tau$ & $21\kappa$ & $42(d-U)$\\\midrule
none & .345 & .345 & .205 & 4.949 & .287\\
$x=.145$ & .3015 & .38125 & .215875 & 5.56525 & .044125\\
$y=.145$ & .38125 & .3015 & .23545 & 5.5145 & .03905\\
$t=.25375$ & .345 & .345 & .281125 & 4.949 & 2.68275\\\bottomrule
\end{tabular}
\end{center}
Thus $\kappa<.266$, $\tau\ge.205$, $\Delta\ge.075$, so $\kappa-\tau<\Delta$ and $\kappa+3t/7<.410\le2\tau$. The same substitutions (Appendix B) give
\[
 H\le.4465,\quad q+4y\le.8815,\quad H+t+(x+y)/3\le.59875,\quad
 38q+72y+9t\le21.897. \tag{15}
\]

\lead{Choice of $V$}Discard the $T$, the assigned longs through $p$, and the exclusions on both sides. By reflection (14) costs less than $q$ on $B$. The total removed mass is at most
\[
 d+q+x+y+t=.690+.95(x+y)+t\le.94375.
\]
At $X$ there are $m-3w+1\ge.996w+1$ required labels above $3w-2$, all long. Removing one vertex loses at most one label. Take a highest-colored retained $V$, reflecting so it is in $A$. Its color $v>3w-2$, its rank $i\ge\tau$, and it survived (13) when applicable.
\nxt
\section{Counting colors at the two long intervals}
Write $V=[a,b]$ as above. We have $a<0$. Equal left tips of $V$ and $X$ would force equal original starts and left flags. Then $b\ge R-\delta$, while $p$ belongs to a strict interior short and $p\le R-\delta$, contradicting $b<p$. For a closed $V$ with $b=0$, the rank $i$ equals the mass $C$ of closed copies of $V$. Indeed a long starting at or before $-L$ and covering $0$ has to be that exact closed interval.

On side $B$ take the union of all neighbors of $X$ of color above $v$ assigned there and all long intervals through $b,R$ missing $0$. The latter are in $B$ through $p$. All higher colors there avoiding $p$ were excluded by maximality of $v$. The union therefore costs at most $H=q+y$, and its portion missing $p$ costs at most $q$. We use this same union throughout.

\subsection*{A short neighbor reaching $X$}
Take a highest-colored short neighbor $S$ of $V$ missing $a$, if one exists. Suppose it is absent or misses $X$. If present, it is strictly between $a$ and $0$. The colors on vertices through $a$ or $0$ cost at most $2-i$ in normalized units, since mass $i$ covers both points. This includes $X,V$.

Represent labels strictly above $v$ and below $m$ by neighbors of $X$, necessarily long. Those missing $0$ cost at most $t+H$. For labels below $v$ use neighbors of $V$. A long uses $a$ or $b$ or is an inner open copy. One through $b$ missing $0$ is interior to $X$ or reaches $R$ via $p$, already within the same $t+H$. An inner open copy of $V$ covers $0$ for $b>0$ and otherwise lies strictly between $a$ and $0$. All short witnesses missing $a$ have at most the color of $S$ when it exists. Replace all labels up to that color by $S$ and its neighbors. These lie strictly between $a$ and $0$ or meet a boundary.

After deleting boundary colors the interior palette costs at most $7(1-i)/3$. Indeed every long strictly between $a$ and $0$ is an inner open copy of $V$, possible here only when $V$ is closed and $b=0$. These cover every interior short. If their mass is $g$, deleting their colors and applying Lemma 4 to the surviving shorts costs at most $g+7(1-i-g)/3$, since mass $i$ spans the segment. Thus
\[
 m/w\le2-i+\tfrac73(1-i)+H+t
 \le\tfrac{13}{3}-\tfrac{10}{3}(.1015)=3.995<3.996, \tag{16}
\]
using $i\ge.1015+.30(H+t)$. Hence $S$ exists and meets $X$.

\subsection*{One interval per label}
Write $u=c(S)<v$. Choose $s\in S\cap V\cap X$ by pairwise intersection, so $0\le s\le b$. Below $u$ list neighbors of $S$ as in Lemma 4. Use $S$ at $u$, neighbors of $V$ strictly between $u,v$, then $V$ at $v$, neighbors of $X$ strictly between $v,m$, and $X$ at $m$. Mark every listed long above $u$ meeting $S$, including $V,X$. Let $f$ be the integer number marked.
\nxt
Put $P=(u+f-(2w-1))/w$. For closed $S$ let $\lambda,\rho$ be the masses of long left and right contacts among the lower choices and marks. Otherwise set both accounting variables to zero, since $P\le0$. In either case (4) gives
\[
 P\le\max\left\{\min(\lambda,\rho),\frac{1+2/w+\max(\lambda,\rho)}3\right\},
 \qquad P-\lambda\le\frac{1+2/w+\rho}3. \tag{17}
\]

\lead{Remaining choices}Every unmarked choice above $u$ that is short meets $V$ and uses $a$ by the choice of $S$. It cannot reach $R$, since $R-a>1$. Every remaining long misses $S$. One chosen at $X$ through $0$ also meets $V$. Longs meeting $V$ use $a$ or $b$ or are inner open copies of $V$. A long through $b$ missing $S$ must start after $s$, so after $0$. Thus it is among the $T$ or passes through $p$ to $R$. A long chosen at $X$ missing $0$ is among the $T$ or on $B$ above $v$.

Let $h$ be the mass of remaining choices through $R$. None covers $0$ as well, since it would cover $s$. By the union bound at the start of Section 8, $h\le H$, and at most $q$ of this mass misses $p$. The other remaining choices use $a$ or are inner open copies of $X$ or $V$.

An inner open copy of $X$ can miss $S$ only when $S$ ends at $0$, since $s\le b<p<R$. An inner open copy of $V$ can miss $S$ only for an originally closed $V$ when $S$ starts at $b$ and includes it. The meeting cannot be at $a$, and a positive overlap survives omitting the outer endpoints.

\subsection*{Ordinary contacts}
Set aside the last case, a closed $V$ with $S$ beginning at $b$ and including it. Every counted left contact of $S$ uses $a$. Indeed, for closed $S$ its left coordinate is greater than $a$ and at most $b$. If it precedes the original right coordinate of $V$, subtracting $L$ puts the contact start strictly before the original start of $V$. If equal, $V$ includes its right end and must omit its left end in the present case. The contact covers the inward tip $a$ even if it omits its left end too.

If $S$ ends after $0$, no inner open copy of $X$ remains. Also $\rho+h\le1$. If $S$ reaches $R$, then $h=0$ and the right contacts form a clique. Otherwise each counted right contact starts strictly between $0,R$ and reaches $R$, by nominal length and strict order of starts. The two groups are distinct. Since at most $1-\lambda$ further mass can use $a$, (17) gives
\[
 m/w\le3-1/w+P-\lambda+h
 \le 11/3-1/(3w)+2H/3<3.996
\]
by $H\le.4465$.

If $S$ ends at $0$, the original facing ends of $S,X$ are included. The right contacts start at $0$ and reach $p\le L-\delta$, so $\rho\le x+y+1/w$, allowing for $X$ itself. Allow the $T$ too. Equations (17) and (15) give
\[
 m/w\le3-1/w+P-\lambda+H+t
 \le10/3+H+t+(x+y)/3<3.996 .
\]
\nxt
\subsection*{Exceptional contact at a closed long interval}
Now $V$ was originally $[a,b]$ and $S$ starts at $b$ and includes $b$. Let $C,D,F$ be the full masses with original intervals $[a,b],(a,b],(a,b)$ respectively, including $V$ in $C$. These counts include vertices outside the chosen list. Write $z=F-C$. Then $\lambda\le C+D$ by the common nominal length. All $T$ meet $S$ and again $\rho+h\le1$ since $S$ ends after $0$.

\lead{Count on the list}Every $C$ vertex meets $S$, so no such vertex can remain unmarked above $u$. There is room for at most $1-C$ remaining mass through $a$, and up to $F$ inner open copies of $V$. Adding $h$ and the first $u$ labels and $f$ marks gives
\[
 4-\eps\le m/w\le 3-1/w+P+h+z . \tag{18}
\]

\lead{Recount at $V$}The colors through $a$ or $b$ cost at most $2-C$, and interior longs at most $F$. This accounts for $V,X$ since $X$ contains $b$. Higher labels than $v$ below $m$ have long witnesses at $X$. Those through $0$ meet $V$ and are already covered. The rest cost at most $H+t$. Every unaccounted lower label has a short witness strictly inside $V$. Delete boundary colors and the colors of the $F$ copies, and keep all surviving interior shorts. Each is covered by every vertex in $C,D,F$. Section 3 and Lemma 4 give
\[
\begin{aligned}
 m/w&\le 2-C+F+\tfrac73(1-C-D-F)+H+t,\\
 10C+4F+7D&\le1+3H+3t+3\eps .
\end{aligned}\tag{19}
\]

\lead{A rank-sensitive count for $b>0$}Now $\delta\le b<p$ and all $T$ cover $b$, so we may omit $t$ from the outside cost. At the largest left tip of a surviving interior short clique, the following disjoint groups of vertices are present.
\begin{center}
\begin{tabular}{@{}ll@{}}\toprule
Position of common tip & Long mass guaranteed there\\\midrule
At or left of $0$ & $i+F$, since $i$ spans $[a,0]$\\
Right of $0$ & $j+t+F$, since $j$ spans $[0,b]$ and the tip is at least $\delta$\\\bottomrule
\end{tabular}
\end{center}
Indeed $F$ misses both ranks by its later start and earlier end. Members of $T$ are outside $A$ and cover every tip from $\delta$ to $b$ when present. The two ranks may overlap, so use their minimum with the indicated adjustment. For an empty palette the capacity is still nonnegative since $i+F\le1$ at $0$. Replacing $C+D+F$ in the short-clique estimate by $\min(i,j+t)+F$ yields
\[
 7\min(i,j+t)+4F+3C\le 1+3H+3\eps . \tag{20}
\]
These are separate bounds on the same palette. No disjointness between the different counts is required.
\nxt
\subsection*{Why the exceptional group could not survive}
By (19) and (15), $7(C+D)\le1+3(H+t)+3\eps\le2.80825<3.5$. Hence $\lambda<1/2$ and $\min(\lambda,\rho)\le\lambda\le(1+2/w+\lambda)/3$. By (17) at least one of $r=\rho,\lambda$ satisfies $3P\le1+2/w+r$. Inserting this into (18) and dropping a positive $1/w$ on the lower side gives
\[
 3z\ge2-r-3h-3\eps . \tag{21}
\]
We show $z\ge\Delta$ in either alternative.

\lead{Right contact}Take $r=\rho$. If $S$ contains $p$, every remaining selection through $R$ avoids $p$, so $h\le q$. Since $\rho+h\le1$, (21) gives $3z\ge1-2q-3\eps$. If $S$ misses $p$, its right tip precedes $p$ since it begins at $b<p$. Every counted right contact starts after $0$ and covers $p,R$, hence belongs to the $y$ mass. Thus
\[
 3z\ge2-3q-4y-3\eps\ge1-2q-3\eps
\]
by $q+4y\le.8815$. This proves $z\ge\Delta$.

\lead{Left contact}Take $r=\lambda$. Using $\lambda\le C+D$ and $h\le H$ in (21) gives $D\ge2-3H-3\eps-3z-C$. Insert this and $F=C+z$ into (19) to obtain
\[
 17z\ge13-24H-3t+7C-24\eps .
\]
Multiplying by three and subtracting $51\Delta$ gives
\[
\begin{aligned}
 51(z-\Delta)&\ge22-21\eps-(38q+72y+9t)+21C\\
 &\ge21.916-21.897+21C>0
\end{aligned}
\]
by (15). Again $z\ge\Delta$.

\lead{Contradiction}For $b>0$, substitute $F=C+z$ into (20). This gives
\[
 \min(i,j+t)+C\le(1+3H+3\eps-4\Delta)/7=\kappa .
\]
Together with $F-C=z\ge\Delta$ this is exactly (13), which $V$ survived. For $b=0$ use (19) instead, dropping $7D\ge0$, to obtain
\[
 14C\le1+3H+3t+3\eps-4\Delta,\qquad
 2C\le\kappa+3t/7<2\tau .
\]
Yet $C=i\ge\tau$. This exhausts the contact cases. The contradiction began with $m/w\ge4-\eps$, including equality. Along with Section 5, this proves Theorem 3.\done

\lead{Integer form}The strict inequality gives $m\le4w-\lfloor w/250\rfloor-1$. In particular at $w=250$ the value $999$ is excluded. Replacing the strict sign by a weak one before rounding would lose that conclusion.
\nxt
\section{What the bounds imply}
For a class $\mathcal C$ let $R(\mathcal C)$ be the infimum of real $r$ for which there exists a finite constant $K$ such that every graph in the class and every order satisfy $m\le rw+K$. The same $K$ must work for all ratios. Write $R_{\rm cl}$ for the class admitting closed representations of at most two positive lengths, $R_{\rm mix}$ for arbitrary endpoint choices with the same length restriction.

For each fixed $L>3$, Theorem 1 gives
\[
 \frac{m}{w}=\frac{13}{5}-\frac1{5k},
 \qquad m-rw=(13-5r)k-1.
\]
The latter is unbounded in $k$ for $r<13/5$. Theorems 2 and 3 give upper coefficients with $K=0$, allowing the empty graph with $w=m=0$ in this non-strict formulation. Thus
\[
 \boxed{\displaystyle\frac{13}{5}\le R_{\rm cl}\le\frac{116}{33}}
 \qquad\qquad
 \boxed{\displaystyle\frac{13}{5}\le R_{\rm mix}\le\frac{999}{250}}.
\]
The lower construction uses a particular order for each instance. Its quantifier on the ratio is essential. For example, closed unit inputs satisfy $m\le2w-1$ by (1). No exact value of either coefficient is determined here.

\subsection*{Comparison with earlier results}
\lead{Closed upper bound}Curbelo [2, Theorem 3.1] gives coefficient $4$ for closed two-count graphs, with $4w-3$ in the proof. To see the finite count, a short witness at a later long vertex has total degree at most $2w-2$ by the two endpoints. That long vertex is still to arrive, so the short witness has color at most $2w-2$. At most $2w-2$ earlier long neighbors contribute additional colors. Including the arrival gives $4w-3$. Short arrivals satisfy (1), and $w=1$ is immediate. Theorem 2 lowers the coefficient by $16/33$. Its integer upper bound $\lfloor(116w-61)/33\rfloor$ is smaller than $4w-3$ from $w=3$ onward.

\lead{Lower examples}The four equal long groups in [2, Theorems 2.5 and 3.2, Figures 5--6] already give a fixed-length benchmark of $5/2$ for First-Fit. The $5k-1$ count at width $2k$ suffices. First-Fit ignores whether the representation is revealed. Varying both the group sizes and the local widths in Section 2 raises the lower coefficient by $1/10$ for the class, also for the mixed class. Related walls and weighted supports occur in Kierstead, Smith and Trotter [3, Figures 3--7]. Their unrestricted setting does not impose two lengths. For earlier work on a bounded range of lengths see [6] and the attribution in [2, Figure 2]. A range restriction alone allows many lengths.

\lead{Arbitrary endpoints}For fully open or closed unit intervals Krekelberg and Liu [4, Theorem 2] give $\lceil7w/3\rceil-2$. Lemma 4 permits both half-open types and marks. For the entire mixed class, the general interval-graph bound $1+(3+2\sqrt2)(w-1)$ of Faghfoor Maghrebi [5, Theorem 1.1] applies via Section 3. Theorem 3 gives a uniform coefficient $1/250$ below four. Curbelo's coefficient four is a benchmark for the closed subclass.

{\small\textbf{Scope.} Comparisons are limited to the identified results.

\textbf{AI disclosure.} Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical arguments and drafted the manuscript. No human verification of the proofs is claimed.}
\nxt
\phantomsection
\section*{References and proof dependencies}
\addcontentsline{toc}{section}{References and proof dependencies}
\begin{description}\raggedright
\item[{[1]}] M. Chrobak and M. \'Slusarek. On some packing problem related to dynamic storage allocation. \emph{RAIRO, Informatique th\'eorique et applications} 22 (1988), 487--499. \href{https://www.numdam.org/item/ITA_1988__22_4_487_0/}{NUMDAM record}.
\item[{[2]}] I. R. Curbelo. Online coloring of short interval graphs and two-count interval graphs. \href{https://arxiv.org/abs/2412.17193v3}{arXiv:2412.17193v3}, 30 April 2026.
\item[{[3]}] H. A. Kierstead, D. A. Smith and W. T. Trotter. First-fit coloring on interval graphs has performance ratio at least 5. \href{https://arxiv.org/abs/1506.00192v1}{arXiv:1506.00192v1}, 2015.
\item[{[4]}] B. Krekelberg and A. H.-H. Liu. On the FirstFit algorithm for online unit-interval coloring. \href{https://arxiv.org/abs/2502.06558v1}{arXiv:2502.06558v1}, 10 February 2025.
\item[{[5]}] S. Faghfoor Maghrebi. First-Fit uses fewer than $(3+2\sqrt2)\omega$ colors on nonempty interval graphs. \href{https://arxiv.org/abs/2612.35875v1}{arXiv:2612.35875v1}, 21 December 2026.
\item[{[6]}] J. Chybowska-Sok\'o\l{}, G. Gutowski, K. Junosza-Szaniawski, P. Mikos and A. Polak. Online coloring of short intervals. \href{https://arxiv.org/abs/1802.09503v4}{arXiv:1802.09503v4}, 3 August 2020. See also \emph{European Journal of Combinatorics} 118 (2024), 103919.
\end{description}

\subsection*{How to check the deductions}
All arguments are finite. The references provide context. The following list identifies the facts used in each proof.
\begin{center}
\begin{tabular}{@{}p{.25\linewidth}p{.69\linewidth}@{}}\toprule
Conclusion & Required steps\\\midrule
Theorem 1 & Section 2 signed overlaps, clique bounds and two arrival tables. Appendix A checks changes of order and multiplicity.\\[4pt]
Theorem 2 & Section 3 tips and witnesses, (1) at the interior short, the local bound (2) and the strict cutoff on both sides.\\[4pt]
Theorem 3 for $L\le3$ & Section 3 color deletion, independent rows and (3), then both counts at the two joins for full rows.\\[4pt]
Lemma 4 & Section 3 tips, list partition (5), contact bounds (6), rank test (7), then the three maxima (8)--(10).\\[4pt]
Selection for $L>3$ & Unit specialization of (4), interior clique (11), exclusions (12)--(14) and affine checks (15).\\[4pt]
Theorem 3 for $L>3$ & Selection, (16), the marked form (17) of (4), ordinary contacts, and the exceptional counts (18)--(21).\\[4pt]
Section 9 & Theorems 1--3 and the divergence of $(13-5r)k-1$ for $r<13/5$.\\\bottomrule
\end{tabular}
\end{center}
Appendix B supplies the four substitutions and examples testing the distinctions between tips, actual intersections and required colors.
\nxt
\appendix
\section{Reproducing the six-site example}
No search for coordinates or arrival orders is needed. The following instructions determine a finite ordered list from $L>3$ and $k\ge1$.

\lead{Coordinates}Use $d=3(L+1)/4$ and, for example,
\[
 \eta=\frac{\min\{1/4,(L-3)/2\}}{6k}.
\]
For each $j=1,\ldots,6$, add $jd+L/2-(3+(u_j-7/4)\eta)/2$ to every start in the unit table of Section 2. Append the right coordinate by adding one. Within each site present the rows of that table in order, with indices increasing. Only after all six unit families append the $b_j$ copies of each long hull as whole groups in order $1,6,2,5,4,3$. The family has $\sum_j(3u_j-2)=42k-12$ short vertices and $\sum_j b_j=14k$ long vertices.

\lead{Hand check at $k=1$}At $u=2$ the three batches have colors $(1,2),(1),(3)$. At $u=3$ they have $(1,2,3),(1,2),(4,5)$. For instance $M_1$ in the latter sees $L_2,R_0,R_1,M_0$, of colors $3,1,2,4$. The 30 shorts are followed by 14 longs with successive blocks
\[
 (4,5),\quad (4,5),\quad (6,7,8),\quad (6,7,8),\quad (9,10),\quad (11,12).
\]
The first two spatial groups form a clique of five. The finite ratio is $12/5$. At $k=2$ it is $25/10$, and at $k=3$ it is $38/15$. Only the third of these three ratios exceeds $5/2$.

\lead{Order and multiplicity tests}In spatial order the first three long groups end at $6k-1,9k-1,11k-1$. Group $4$ takes $6k$ through $8k-1$. Group $5$ fills $4k$ through $6k-1$, skips group $4$'s colors and takes $8k$ through $9k-1$. Group $6$ takes $6k$ through $8k-1$. The peak is $11k-1$. Reflecting space and carrying the original order with the vertices instead preserves all earlier adjacencies.

Delete one copy of $G_5$ in the original order. Its palette ends at $9k-2$, so $G_4$ takes $9k-1$ through $11k-2$. Its first color repeats the last of $G_2$ across a gap. Thus $G_3$ starts at $11k-1$ and ends at $13k-2$, still at width $5k$. This tests the use of a union of colors.

\lead{Stability}For each pair take the smaller right coordinate minus the larger left coordinate. Let $\gamma$ be the least absolute value of these differences. Section 2 gives $\gamma>0$. Translating each interval independently by less than $\gamma/4$ in magnitude changes each difference by less than $\gamma/2$. Thus every sign persists, even if coincident copies are separated. The lengths remain fixed. No common positive margin over all $L,k$ is required.

\lead{Boundary}At $L=3$, $d=3$. Adjacent closed sites merely touch, and removing one facing endpoint breaks that edge. The allotted segment has length three while the unit span is strictly larger. This construction gives no conclusion at that ratio.
\nxt
\section{Checks for the upper bounds}
\lead{Arithmetic certificate for Section 7}All entries below are terminating rationals. For the first three rows of the table in Section 7 both positive parts in (14) are active, giving
\[
 42(d-U)=42d-21\tau-2(21\kappa)+21(x+t).
\]
For the fourth both vanish and the expression is $42(d-\tau)$. For example at the $y$ intercept the first expression is $42(.38125)-21(.23545)-2(5.5145)=.03905$. The four affine tests in (15) use these same vertices.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}\toprule
Nonzero entry & $H$ & $q+4y$ & $3(H+t)+x+y$ & $38q+72y+9t$\\\midrule
none & .345 & .345 & 1.035 & 13.11\\
$x=.145$ & .38125 & .38125 & 1.28875 & 14.4875\\
$y=.145$ & .4465 & .8815 & 1.4845 & 21.897\\
$t=.25375$ & .345 & .345 & 1.79625 & 15.39375\\\bottomrule
\end{tabular}
\end{center}
Dividing the maximum of the third expression by three gives $.59875$. The last is below $22-21\eps=21.916$. In the total removal bound the coefficient of $x+y$ is $1+.25-.30=.95$. The maximum $.94375$ occurs at the $t$ intercept.

\lead{Colors and ties}In order $[0,1],[3,4],[1,2]$ the colors are $1,1,2$. Removing only the first vertex leaves label $1$ but strands label $2$. Section 3 deletes whole colors. At ratio three the row $[-1,0],(0,1),(1,2),(2,3),[3,4]$ is independent and every member meets $[0,3]$. Five positions need not supply five colors.

For the suffix in Section 4 take $X=[0,2]$, $V=[-1,1]$, $U=[-1,1)$ and $S=[1,1.5]$. Putting $V$ before $U$ would leave a suffix member missing the common point $1$. For the strict rank count, the test numbers $w=21,m=72,s=10,e=4$ satisfy $2e=s-2$ and $2w/3-1=s+3e/4$. These numbers test the arithmetic only. Weakening the strict sign would lose the exclusion.

\lead{Two meanings of outside}For $S=[0,1]$, the interval $[.1,1.1]$ meets $[.5,1.5]$ outside $S$ but misses its tip $1.5$. It also meets $S$ and covers $1$. The ranked tip charge in (7) is for witnesses disjoint from $S$, with those meeting $S$ counted separately.

\lead{Opposite tips}For $X=[0,L]$ and $S=[-1,0]$, the long $[0,L)$ meets $S$ and misses $L$. Section 8 uses $p$ here. For $V=[-L,0]$ and $S=[0,1]$, the long $(-L,0]$ meets $S$ and misses $-L$, while $(-L,0)$ misses $S$ and both tips of $V$. The separate masses $D,F$ in (19) account for these two effects.
\end{document}